\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{174C61}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A signed two-sweep algorithm for counting nonattacking queens},
pdfauthor={Gabriel Arellano}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vset}{\mathcal V}
\newcommand{\N}{\mathbb N}
\newcommand{\code}[1]{\texttt{#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A signed two-sweep algorithm for\\[3pt] counting nonattacking queens\par}
\vspace{8pt}
{\large \href{https://github.com/gabrielareto/queens-lab/issues}{Gabriel Arellano}}\quad $\cdot$\quad 2 January 2027\quad $\cdot$\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
\end{center}
\begin{abstract}
We count sets of $k$ nonattacking queens for every $k$ on a square board
with arbitrary forbidden cells. Two row sweeps accumulate signed sums
indexed by columns and marked diagonals. We prove that the cancellations
survive a combination of cost inequalities and separate scheduling tests
for the two slopes. On odd boards the longer sweep can stop one row early.
Its last layer can be queried one mask at a time with the final tests
removed. The guarantee is equality after multiplication by a compatible
entry from the other half. Equality of the queried entries themselves
can fail. For distinct targets, the inverse recurrence requests each source
mask at most $4n+1$ times per layer. We give Lean proofs of the mathematical
recurrences and report a comparison with direct search.
\end{abstract}

\section{The counting problem and the point of the split}
Write $[n]=\{0,\ldots,n-1\}$, $n>0$. Let $Q_U(k)$ count the $k$-element
subsets of $U\subseteq[n]^2$ on which each of
$r,c,c-r,c+r$ is injective. Forbidden cells never screen a diagonal.
The output is the coefficient vector of $\sum_k Q_U(k)t^k$, with no
quotient by symmetry. On a full board this is a row of OEIS A348129
\cite{oeis}. Its last entry is the ordinary $n$-queens count.

A direct sweep stores occupied lines and forgets diagonals as they cease
to matter. Rivin and Zabih credit John Lamping for this device
\cite[\S3.2]{rz}. For $k=n$ the resulting $O^*(8^n)$ time bound also
holds with holes \cite[Theorem 5.1]{mit}. Splitting queens placements
into parts and testing diagonal compatibility is also established
\cite{qjh,kluev}. For fixed disjoint column sets, the unfiltered join
below is exactly the disjoint-sum identity of Bj\"orklund et al.\
\cite[\S2, Eq.~(1)]{bhkk}. It uses a sum over supersets on each side.

Our question is which terms can be discarded \emph{during} those
transforms. A partial placement with a diagonal conflict has contributions
of both signs. Pruning one path can destroy a cancellation. A second
problem arises at an odd cut, where the longer side may have a large
last layer. The shorter side can supply the evidence needed to skip the
last tests on the longer side. Theorems~\ref{t:count} and~\ref{t:odd}
give these statements. Theorem~\ref{t:reads} controls the resulting
requests to the preceding layer.

\section{A recurrence on selected diagonals}
Fix a sweep direction $s$, top ($+$) or bottom ($-$), and a height $A$.
After $p$ rows its reference row is $r_+(p)=p$ or $r_-(p)=n-1-p$.
A diagonal has label $(+,c-r)$ or $(-,c+r)$. The set $\vset_s(p)$
contains every label meeting the reference row at a column in $[n]$.
This definition uses integer rows even just outside the board.

Write $T_s^A(p;C,I)$ for a table entry with used columns $C$ and a
\emph{selected} set of labels $I$. At $p=0$ only $(\varnothing,\varnothing)$
has value one. Other entries are zero. From each nonzero entry either
skip the row or use a free column $c$ with $(r_s(p),c)\in U$. Let $C'$
be the updated columns and $X$ the two incident labels, empty on a skip.
For every $O\subseteq X$ form $M=(I\setminus X)\cup O$. If
$M\subseteq\vset_s(p+1)$ and the tests of Section~\ref{sec:tests} pass at
the destination, add
\begin{equation}\label{transition}
 T_s^A(p+1;C',M)\mathrel{+}=
 (-1)^{|I\cap X|} T_s^A(p;C,I).
\end{equation}
All additions take place in $\mathbb Z$. Sum equal keys before
discarding zeros. In particular a diagonal can close and reopen at
the same square.

\paragraph{Why the signs work.}
First retain only visibility. Fix an assignment of at most one permitted
cell per processed row with distinct columns, called a rook prefix.
For each diagonal, list the successive times it is touched. Between
two consecutive touches it can be selected or left unselected.
A selection survives all intervening rows since its column moves
monotonically between two board columns. It contributes a factor $-1$
at the next touch. The choice at the last touch is forced by the
requested mask. It is feasible exactly when each requested label was
touched and is visible at the destination. Thus every repeated label
gives a factor $1-1$. The prefix contributes one precisely when it is
internally nonattacking and the mask is a visible subset of its touched
labels. Otherwise it contributes zero.

\paragraph{The cut.}
Take $a+b=n$ with $a,b\le\lceil n/2\rceil$.
Set $H(C,M)=T_+^a(a;C,M)$, $B(D,M)=T_-^b(b;D,M)$
and $K=\vset_+(a)\cap\vset_-(b)$.
\begin{theorem}[Guarded counting]\label{t:count}
With all the tests below, for every $k\in\N$,
\begin{equation}\label{join}
 Q_U(k)=\sum_{M\subseteq K}(-1)^{|M|}
   \sum_{\substack{C,D\subseteq[n],\ C\cap D=\varnothing\\ |C|+|D|=k}}
   H(C,M)B(D,M).
\end{equation}
\end{theorem}
For the unfiltered formula, two internally legal halves with disjoint
columns share some set $Y$ of diagonals. Each crosses both reference
rows, so $Y\subseteq K$. The coupled sum is
$\sum_{M\subseteq Y}(-1)^{|M|}=[Y=\varnothing]$.
Splitting a placement at the cut is unique. We next show that the
tests preserve each required product.

\section{The tests and their justification}\label{sec:tests}
For a visible label let $i$ be its column at the reference row if the
label sign is $s$, and $n-1$ minus its column otherwise. Record the
two sets of indices as $L,R$, respectively. Both indices move up by
one per step. A queen in column $c$ with $t$ intervening rows has
indices $c+1+t$ and $n-c+t$ when visible. Sums over $L\uplus R$ count
an index in both sets twice. Define $\bar C=\{n-1-c:c\in C\}$.

\paragraph{Schedules.}
For $(L,C)$ and independently for $(R,\bar C)$, require an injection
$f$ from the first set to $[n-p]$ such that $i\mapsto i+f(i)$ is
injective, takes values in $[n]$ and avoids the second set.
The two schedules need not agree. They ignore $U$ on future rows.
A finite test proceeds by skipping a time or assigning a single pending
index to the current time, reserving its free column, then advancing
all remaining indices. A branch succeeds if all marks close within $n-p$ steps.

\paragraph{Costs.}
Write $[x]_+=\max(0,x)$,
$\beta=1.023$, $u=0.05775$, $v=0.0807$ and $z=u^2+v^2$.
Use the following functions, with exact rational constants.
\begin{align*}
 w(s)&=\big[[\beta-s]_+^2-z\big]_+,&
 d(s)&=[z-(s-\beta)^2]_+,\\
 h(x)&=2[(x-\tfrac12)^2-u^2]_+,&
 g(y)&=2\big[[\beta-\tfrac12-y]_+^2-v^2\big]_+,\\
 e(y)&=z-(\beta-1)^2+2(\beta-1)y .
\end{align*}
Write $w_i=w(i/n)$, $d_i=d(i/n)$ and sample $h_i,g_i,e_i$ at
$(i+1/2)/n$. Put $h(C)=\sum_{c\in C}h_c$, $G(t)=\sum_{i<t}g_i$,
$E(t)=\sum_{i<t}e_i$ and $\Delta=2\sum_{i=1}^{2n-1}d_i$.

The integer tests multiply these costs by $(20000n)^2$. Equivalently, divide the real-test weights in Lean by their common factor $1.548$ before multiplying. Require
\begin{align}
 \sum_{i\in L\uplus R}w_i &\le h(C)+G(p)+\Delta,\tag{P}\label{past}\\
 \sum_{i\in L\uplus R}w_{n-i+j}
 &\le h([n]\setminus C)+\Delta+G(n-p+j)-G(j)\notag\\
 &\hspace{12mm}+ E(A-p+j)-E(j)
 \qquad(0\le j\le p).\tag{S}\label{future}
\end{align}
Call the schedules together with \eqref{future} the \emph{future tests}.
The height $A$ stays fixed throughout a sweep.

\paragraph{Two elementary inequalities.}
For $0\le x\le1$ and $y\ge0$, let $s_1=x+y$ and $s_2=1-x+y$.
Then
\begin{align}
 w(s_1)+w(s_2)&\le h(x)+g(y)+d(s_1)+d(s_2),\label{piece}\\
 w(s_1)+w(s_2)&\le h(x)+g(y)+e(y).\label{local}
\end{align}
Indeed $w(s)\le(s-\beta)^2-z+d(s)$. If $y\le\beta-1/2$,
summing the two quadratics before adding $d$ gives
$2(x-1/2)^2+2(\beta-1/2-y)^2-2z\le h(x)+g(y)$.
Otherwise $[\beta-s_i]_+\le|x-1/2|$ and each $w(s_i)\le h(x)/2$.
For \eqref{local}, if both $w$ terms vanish we are done. A positive
$w$ forces its $d$ to vanish. For the other argument $s\le1+y$,
expand $(s-\beta)^2$ about $1$ to get $d(s)\le e(y)$, using
$\beta\ge1$ and $z\ge(\beta-1)^2$.

\begin{proof}[Proof of Theorem~\ref{t:count}]
We work first with a fixed rook prefix.

\emph{Past costs.} For an internally nonattacking prefix the two lists
$c+1+t,n-c+t$ are each injective as the queen varies. Sum
\eqref{piece} over its queens, taking $x=(c+1/2)/n$ and $y=(t+1/2)/n$.
These algebraic lists include labels already off the board.
The two $d$ sums cost at most $\Delta$ and the age costs at most $G(p)$.
By nonnegativity this proves \eqref{past} for every visible subset of
touched labels. More generally, replacing each age by $t+j$ replaces
$w_i$ by $w_{i+j}$ and $G(p)$ by $G(p+j)-G(j)$ for $p+j\le n$.
All shifted indices remain in $\{1,\ldots,2n-1\}$.

\emph{Backward propagation.} Suppose a destination after $p+1$ rows
passes the future tests. Take a predecessor in \eqref{transition}
whose marks are visible and touched. A persistent index $i$ becomes
$i+1$, so its charge in \eqref{future} at $j$ equals the new charge
at $j+1$. If column $c$ is played, the removed indices can only be
$c$ and $n-1-c$ in their respective orientations. Their charges sum to
at most $w_{n-c+j}+w_{c+1+j}\le h_c+g_j+e_j$ by \eqref{local}.
This is exactly the change in the right side from $(p+1,j+1)$ back
to $(p,j)$. New marks have nonnegative charge. On a skip the same
argument uses only $g_j+e_j$. For each schedule discard new openings,
delay the surviving assignments by one and, if necessary, close the
old incident mark at time zero. Its column was free and cannot be
assigned later since the destination has already occupied it.
Thus every relevant predecessor passes the future tests.

\emph{Cancellation with the tests.} Induct on the length for a fixed
prefix. Every nonzero path has only touched, visible marks. If the
future tests pass at its destination, all relevant predecessor terms
agree by induction with the visibility-only recurrence. Their sum
before the past test is therefore the unfiltered value. If this is
nonzero the prefix is internally legal, so the past test passes.
If it is zero, the past test leaves zero. The initial empty state
passes all tests. The resulting coefficient equals the unfiltered
one multiplied by the indicator of the future tests. This argument
allows a predecessor prefix that already contains a conflict.

\emph{The other half supplies the future.}
For two internally legal halves with disjoint columns and $M\subseteq Y$,
each selected index $i$ has opposite index $n-i$ in the other orientation
at the cut. In that half choose the queen touching its label. Its age
gives a closing time, with its column in the appropriate orientation
equal to $i$ plus that time. For a fixed slope, times and columns are
distinct and avoid the current occupied columns in the required
coordinates. Apply the shifted past estimate to that opposite half of
height $n-A$ at every $j\le A$. Its columns cost at most
$h([n]\setminus C)$, and the $E$ terms cancel at $p=A$.
This proves \eqref{future}. Hence every nonzero unfiltered product
survives. Each filtered product with zero unfiltered value remains
zero. Aggregation by key preserves the fixed-prefix sums by linearity,
since future transitions use only that key and the row, direction,
height and board. Equation~\eqref{join} follows.
\end{proof}

\section{Querying the longer half}
A query for mask $M$ inverts one step. For each row choice $o$
with incident set $X=X(o)$, the outgoing selection is forced to be
$M\cap X$. For each $J\subseteq X$ read the predecessor group
\begin{equation}\label{query}
 I=(M\setminus X)\cup J,\qquad\text{with multiplier }(-1)^{|J|}.
\end{equation}
Scan its columns, checking the same row eligibility and accumulating
by updated column set. Apply the destination tests and visibility.
This is exactly one slice of the next layer by \eqref{transition}.
Possible target masks can also be generated forwards from supported
masks, testing eligibility against empty columns and keeping visible
destinations. This gives a superset since ignoring occupied columns,
other tests and cancellation can only add candidates.

For $n=2a+1$, put $b=a+1$ and $T=T_-^b(a)$.
Let $F(D,M)$ be the result of \eqref{query} on $T$ at row $a$,
keeping ordinary row eligibility and visibility but omitting
\eqref{past}, \eqref{future} and the two schedules at the destination.
\begin{theorem}[Odd cut]\label{t:odd}
For all masks $M$ and $C\cap D=\varnothing$,
\begin{equation}\label{pair}
 H(C,M)B(D,M)=H(C,M)F(D,M).
\end{equation}
Thus one can restrict \eqref{join} to masks supported by $H$ and query
$F$ on demand. If $U$ is invariant under $(r,c)\mapsto(n-1-r,c)$,
the single prefix $T$ suffices for both factors.
\end{theorem}
\begin{proof}
If $H(C,M)=0$ the product vanishes. Otherwise there is a witnessing
legal upper placement touching $M$. If $M$ fails bottom visibility
both bottom values vanish. In the remaining case that upper witness
supplies the bottom future tests for $D,M$ exactly as at the end of
the preceding proof. This uses only the upper placement and disjointness.
Even if the lower prefix extended to the middle row has a conflict,
backward propagation still makes the sum before the final past test
equal to the unfiltered value. The past test cannot change it.

For row symmetry let $\rho$ reflect physical diagonal labels,
$(+,d)\leftrightarrow(-,d+n-1)$. Reflection preserves the oriented
indices and the columns. For $p=a$, increasing $A$ from $a$ to $a+1$
adds only the nonnegative $e_j$ on the right of \eqref{future}.
By the fixed-prefix identity, $H(C,M)$ is therefore
$T(C,\rho M)$ with the height-$a$ bottom tests reapplied at $(C,\rho M)$.
The queried longer side still uses $M$. This also proves that the
reflected support of $T$, restricted to subsets of $K$, suffices.
\end{proof}

\paragraph{Why the product matters.}
For $n=3$ allow only $(1,1)$, put $D=\{1\}$ and
$M=\{(+,0),(-,2)\}$. The query gives one. In the full bottom
table $L=R=\{2\}$, and at $j=0$ the scaled left and right sides of
\eqref{future} are $3\,353\,706\,422$ and $2\,486\,387\,550$.
Thus $B=0$. The upper table cannot supply this mask.
Disjointness is also essential. For $n=5$ allow only
$(1,0),(2,1),(4,0)$ and take $M=\{(+,-1)\}$,
$C=\{0\}$, $D=\{0,1\}$. Here $H=F=1$ while $B=0$.
The bottom mark meets occupied column zero on the next row and then leaves the board. Both tests are reproduced in \code{tiny.cpp}.

\newpage
\begin{theorem}[Reads per source]\label{t:reads}
Fix a row and a predecessor mask $I$. Over any set of distinct target
masks the number of triples $(M,o,J)$ satisfying \eqref{query} with
$J\subseteq X(o)$ is at most $4n+1$.
\end{theorem}
\begin{proof}
For fixed $I,o$ necessarily $J=I\cap X$ and
$M\setminus X=I\setminus X$. There are at most $2^{|X|}$ choices
of $M\cap X$. A skip gives one and the $n$ columns give four each.
\end{proof}
With an index by mask and one scan of each requested group for all
columns, the bound gives at most $(4n+1)|\supp T|$ visits to nonzero
entries. With $V$ the target set there are also up to $(4n+1)|V|$
lookups including misses. This accounting excludes index construction,
schedules, accumulation and the disjoint-column join.

\paragraph{Implementation for an odd board.}
The following pseudocode returns all coefficients together. A group is
a map from column sets to integers.
\begin{quote}\small\ttfamily
T = sweep(bottom, height=a+1, steps=a)\\
H = reflected short view of T if symmetric, else sweep(top,a,a)\\
Q[0..n] = 0\\
for each distinct supported mask M of H contained in K\\
\hspace*{1em}F = query(T, middle row, M, visibility only at destination)\\
\hspace*{1em}for each C in H[M] and D in F with empty intersection\\
\hspace*{2em}Q[size(C)+size(D)] += sign(M) * H[M][C] * F[D]\\
\hspace*{1em}release F\\
return Q
\end{quote}

\section{What was checked and measured}
\paragraph{Formal statements.}
The package contains an independent statement module, \code{Challenge},
and the proof module \code{Solution}. Within \code{DP622}, the nine
comparison targets are as follows. In the first two rows the prefix
\code{Scaled} refers to the integer tests.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Namespace and declarations & Mathematical content\\
\midrule
\code{Scaled.countZ}, \code{oddZ}, \code{sharedZ} & Counts, odd cut and reflection\\
\code{Scaled.runZ\_eq}, \code{query\_stepZ} & Scaling and full-test query\\
\code{Grouped.run\_eq}, \code{pair\_entry} & Prefix aggregation and \eqref{pair}\\
\code{Grouped.candidates\_cover}, \code{read\_bound} & Mask coverage and Theorem~\ref{t:reads}\\
\bottomrule
\end{tabular}
\end{center}
The formal query specifies one output column set at a time. The
single-scan implementation is a way to evaluate those sums.
Theorems concern mathematical integers and finite sets. As in the
distinction between program and model in Filli\^atre's work on
backtracking \cite[\S\S4.2--5]{why}, they leave machine arithmetic,
memory access and the compiled program outside the proof.

\paragraph{Comparison with materialized layers.}
The GNU C++17 implementation on GitHub uses mode 0, with packed
keys for $1\le n\le13$. On odd boards it reconstructs the middle row.
For $n=11,13$ it also uses queries to build layer $a$.
The \code{--full-layer} control materializes the layers instead.
In an earlier paired experiment on the full $13\times13$ board,
median elapsed time fell from 38.02 to 11.66 seconds and median peak
resident memory from 3077.55 to 341.94 MiB (two completed runs each).
Two additional control runs on this board received SIGKILL.
These medians concern completed runs only. Several changes act
together. The number of compatible nonzero column pairs visited
remained $851\,530\,707$ in both modes.

\newpage
\paragraph{Comparison with direct search.}
In a separate experiment we timed a direct bitboard search.
It credits every nonempty placement when the last queen is added,
counting eligible positions in bulk. It exploits column reflection
when available. The signed program can exploit row reflection.
Both compute every coefficient. Each row gives the median of three
runs per program on full boards, in seconds.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & Direct & Signed & Signed / direct\\
\midrule
11 & 0.0778 & 0.3305 & 4.25\\
12 & 0.6727 & 3.1249 & 4.65\\
13 & 7.6423 & 12.8326 & 1.68\\
\bottomrule
\end{tabular}
\end{center}
Runs used a shared Linux host, one pinned logical CPU, Xeon Platinum
8573C, GCC 14.2, \code{-O3 -march=native}, alternating program order
between repetitions. All coefficient vectors agreed on full boards
and with the top left cell forbidden through side 13. A separate
subset enumeration agreed with the signed implementation on all
$66\,066$ allowed-cell patterns for $1\le n\le4$.
The measurements establish no crossover or advantage for counting
only $n$ queens. Raw records and the testing protocol are available on GitHub.

\paragraph{Open questions.}
Can one bound total work, including the schedules and the disjoint
join, sharply enough to improve the exponential base for a single
specified choice of tests? Can joint schedules for both slopes cut
the support substantially while retaining backward propagation?
In practice, can a faster column join reverse the comparison on
an odd board within a fixed memory budget?

\section*{Contributions and reproducibility}
Gabriel Arellano proposed studying restricted partitions of the
square-index sum and residue data, pursued board growth and localized
cuts, and directed the computational investigation. He selected the
transfer of a column test from a separate conversation, prioritized
joint feasibility, and requested formal verification, adversarial
checks and a reduction in join cost. OpenAI ChatGPT and Codex agents, including GPT-6, developed the signed expansion, cost tests, scheduling
arguments, two sweeps, odd reconstruction, proofs, software, tests and
manuscript. Separate AI readers checked the correspondence between
the statements and their formal versions. The repository file
\code{CONTRIBUTIONS.md} distinguishes the origin of each result from
the decision to transfer it across conversations and records gaps
in the evidence. Arellano reports that he directed the process and personally checked and understood none of the mathematical proofs.
The project label DP622 identifies the files only. No numerical exponential base is asserted here.

\paragraph{How to inspect the result.}
The \href{https://github.com/gabrielareto/queens-lab/tree/09b904b2a092a07a697074165439a7726e077ad5}{source snapshot at \code{09b904b2a092}}
contains the proof, a target list, the evaluation code, raw records,
the \href{https://github.com/gabrielareto/queens-lab/blob/09b904b2a092a07a697074165439a7726e077ad5/PRIOR.md}{extended bibliography}
and the \href{https://github.com/gabrielareto/queens-lab/blob/09b904b2a092a07a697074165439a7726e077ad5/CONTRIBUTIONS.md}{technical contribution statement}.
Start with \code{Cells.placements} and \code{Scaled.countZ} in
\code{Challenge.lean}. Only the independent statement module uses
proof placeholders. The proof module imports Mathlib directly.
The \href{https://github.com/gabrielareto/queens-lab/actions/runs/53277241504}{workflow for this commit}
records the build and comparison checks. Its
\href{https://github.com/gabrielareto/queens-lab/attestations/90054091}{signed report}
covers the formal comparison. The experiments ran separately.
\href{https://github.com/gabrielareto/queens-lab/issues}{Correspondence and corrections} are welcome.
\newpage
\section*{Technical attribution across discussions}
\paragraph{The initiating question.}
Numbering a cell by $1+nr+c$ fixes the sum of indices for a full
placement. For $n-1$ queens in distinct rows and columns the deficit
from that sum identifies the missing row and column. The diagonal
test remains essential. Arellano identified the partition and residue
questions and asked whether one could exploit the deficit recursively.
The deficit observation appears in a follow-up quoting an earlier
assistant response. The transfer supports credit for pursuing the
consequence separately from credit for deriving the observation.
The proposed conflict-directed insertion cuts were a human suggestion.
We have no evidence that the signed expansion was derived from those
cuts. Neither a growth recursion nor a conjecture on asymptotics is used.

\paragraph{From a column test to a schedule.}
A separate discussion about spatial structure and the cost of branching
produced a test assigning free arrival columns to pending marks in
their permitted intervals. The surviving handoff credits the assistant
with the test and its patch. Arellano selected it for integration and
asked for its effect on the exponential rate. Subsequent AI work found
that projected columns could invalidate the argument. Later exercises
on joint feasibility and the explicit instruction to combine the results
led to checking distinct times \emph{and} distinct columns within a
single assignment per slope. The record leaves several intermediate
prompt authors unresolved. Quoting a result in a new discussion is
insufficient evidence that the sender derived it.

\paragraph{From a proof to an implementation.}
The AI development moved from fixed row assignments to sparse sums
after each row, then to integer tests and inversion at the middle row.
Independent AI readings of the types and small counterexamples narrowed
the equality claim to products with disjoint columns. Comparing with a
direct solver changed the practical assessment. These reviews share a
model environment and may have correlated errors. The evidence does
not identify every model revision or support fractional authorship
estimates.

\end{document}